\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={An algebraic Lindemann--Weierstrass theorem for E-functions},
 pdfauthor={\'Eric Delaygue}}
\calclayout
\allowdisplaybreaks[1]
\newtheorem{theo}{Theorem}[section]
\newtheorem{prop}[theo]{Proposition}
\newtheorem{cor}[theo]{Corollary}
\newtheorem{lem}[theo]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[theo]{Remark}
\newtheorem{ex}[theo]{Example}
\numberwithin{equation}{section}
\newcommand{\bC}{\mathbb C}
\newcommand{\bQ}{\mathbb Q}
\newcommand{\bZ}{\mathbb Z}
\newcommand{\bN}{\mathbb N}
\newcommand{\Qbar}{\overline{\bQ}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\dd}{\mathrm d}
\newcommand{\trans}{\mathrm{t}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Gal}{Gal}
\begin{document}
\title[Algebraic independence of $E$-values]{An algebraic Lindemann--Weierstrass theorem\\ for $E$-functions}
\author{\'Eric Delaygue}
\address{Université Lyon 1, Ecole Centrale de Lyon, INSA Lyon, Université Jean Monnet, CNRS, ICJ, UMR 5208, Lyon, France}
\email{\href{mailto:delaygue@math.univ-lyon1.fr}{delaygue@math.univ-lyon1.fr}}
\date{December 23, 2026}
\subjclass[2020]{11J85, 11J91, 34M40}
\keywords{$E$-functions, algebraic independence, differential Galois groups, singularities of $G$-functions}
\begin{abstract}
Let $f$ be an $E$-function in Siegel's sense and let $\mathfrak{S}$ be the set of finite
nonzero points at which some analytic continuation of its associated
$G$-function is singular. We prove that transcendental values $f(\alpha_1),\ldots,f(\alpha_n)$
at algebraic points are algebraically independent if, for every
$\rho_1,\ldots,\rho_n\in \mathfrak{S}$, the numbers $\alpha_i/\rho_i$ are linearly
independent over $\bQ$. We give a version for several functions and show
that both criteria are optimal. The proof uses the lifting theorem for
$E$-functions and the action
of conjugate exponential tori on the space of solutions of a differential
system. We apply the result to generalized hypergeometric functions.
\end{abstract}
\maketitle

\begin{quotation}
\normalfont\Small
\textsc{A note on the present version.}\enspace
The purpose of this preliminary version is to place the result and its proof on record. Mathematicians wishing to study the proof may prefer to wait for the forthcoming arXiv version, which is being prepared specifically for a mathematical readership. The author conceived the main theorem as an algebraic analogue of his earlier criterion for the linear independence of values of \(E\)-functions. The proof was developed through mutual assistance between the author and artificial intelligence systems. A formalization of the proof in Lean is in preparation.
\end{quotation}

\section{Introduction}\label{sec:introduction}

The Lindemann--Weierstrass theorem asserts that the exponentials of
distinct algebraic numbers are linearly independent over $\Qbar$.
It follows that, if $\alpha_1,\ldots,\alpha_n$ are algebraic numbers
linearly independent over $\bQ$, then
$e^{\alpha_1},\ldots,e^{\alpha_n}$ are algebraically independent over
$\Qbar$.

In \cite{Del} we proved an analogue
of the linear statement for $E$-functions. The aim of this paper is to
obtain an analogue of the algebraic statement.

\subsection{The criterion}
We use Siegel's definition of $E$-functions, recalled in
Section~\ref{sec:arithmetic}. To an $E$-function $f$ we associate the
$G$-function $\psi(f)$ in the broad sense, defined by
$$
 f(z)=\sum_{m=0}^\infty a_m\frac{z^m}{m!},
 \qquad
 \psi(f)(z)=\sum_{m=0}^\infty a_m z^m .
$$
We denote by $\mathfrak{S}(f)$ the set of finite nonzero points at which some
analytic continuation of the germ $\psi(f)$ at $0$ is singular. This is
a finite subset of $\Qbar^\times$. Put
$$
 \Sigma(f)=\{1/\rho:\rho\in \mathfrak{S}(f)\}.
$$
For instance, $\psi(e^{az})=(1-az)^{-1}$ and $\Sigma(e^{az})=\{a\}$
if $a\in\Qbar^\times$. We call the elements of $\Sigma(f)$ the
\emph{nonzero phases} of $f$. The interpretation of these numbers as
exponents of the formal exponential factors at infinity is given in
Theorem~\ref{thm:phases}.

For $E$-functions $f_1,\ldots,f_n$ in the strict sense, the linear
criterion of \cite{Del} reads as follows. If the sets $\Sigma(f_i)$ are
pairwise disjoint and the $f_i(1)$ are transcendental, then
$1,f_1(1),\ldots,f_n(1)$ are linearly independent over $\Qbar$.

\begin{theo}\label{thm:uniform}
Let $f_1,\ldots,f_n$ be $E$-functions such that $f_1(1),\ldots,f_n(1)$
are transcendental. Assume that for every choice
$\lambda_i\in\Sigma(f_i)$, $1\leq i\leq n$, the numbers
$\lambda_1,\ldots,\lambda_n$ are linearly independent over $\bQ$.
Then $f_1(1),\ldots,f_n(1)$ are algebraically independent over $\Qbar$.
\end{theo}

For $\alpha\in\Qbar^\times$ we have
$\psi(f(\alpha z))(t)=\psi(f)(\alpha t)$, whence
$\Sigma(f(\alpha z))=\alpha\Sigma(f)$. Thus the normalization of the
point of evaluation to $1$ allows different points for different
functions. Taking $f_i(z)=f(\alpha_i z)$ gives the following result.

\begin{cor}\label{cor:one-function}
Let $f$ be an $E$-function and let $\alpha_1,\ldots,\alpha_n$ be nonzero
algebraic numbers such that $f(\alpha_1),\ldots,f(\alpha_n)$ are
transcendental. Assume that for every $\rho_1,\ldots,\rho_n\in \mathfrak{S}(f)$
the numbers
$$
 \frac{\alpha_1}{\rho_1},\ldots,\frac{\alpha_n}{\rho_n}
$$
are linearly independent over $\bQ$. Then
$f(\alpha_1),\ldots,f(\alpha_n)$ are algebraically independent over
$\Qbar$.
\end{cor}

Taking $f(z)=e^z$ gives the algebraic form of the Lindemann--Weierstrass
theorem. For two arguments the condition on their ratio is
$$
 \frac{\alpha_2}{\alpha_1}\notin
    \bigcup_{\rho,\sigma\in \mathfrak{S}(f)} \frac{\rho}{\sigma}\,\bQ^\times .
$$
In the linear criterion the excluded set consists of the ratios
$\rho/\sigma$ themselves. The extra exclusions are necessary already
for the exponential, since $e^2$ is the square of $e$.

\subsection{The choice of the hypothesis}
Let $A_1,\ldots,A_n$ be finite subsets of a rational vector space. We
shall use the following form of \emph{transversal independence}:
\begin{equation}\tag{T}\label{eq:T}
 a_i\in A_i\cup\{0\},\quad q_i\in\bQ,\qquad
 \sum_{i=1}^n q_i a_i=0
 \quad\Longrightarrow\quad q_i a_i=0\quad(1\leq i\leq n).
\end{equation}
Thus one may select a nonzero vector from each of any number of the
sets. If every $A_i$ contains a nonzero vector, any partial selection
can be completed. This applies to the sets in Theorem~\ref{thm:uniform},
since $\mathfrak{S}(f)$ is empty only for a polynomial
(Corollary~\ref{cor:polynomial}). With form~\eqref{eq:T}, one may
allow algebraic values and discard them before applying the theorem.
In particular, under~\eqref{eq:T} for the sets $\Sigma(f_i)$ we have
$$
 \trdeg_{\Qbar}\Qbar(f_1(1),\ldots,f_n(1))
   =\#\{i:f_i(1)\notin\Qbar\}.
$$

The directness of the sum of the spaces $\Span_{\bQ} A_i$ implies
\eqref{eq:T}. The converse fails even for
$$
 A_1=\{a,b\},\qquad A_2=\{a+b\},
$$
where $a,b$ are linearly independent over $\bQ$. In this case the
second space is contained in the first. In Section~\ref{sec:hyper}
we give an example with two values of the same hypergeometric function
for which the two spaces coincide. On the other hand, testing pairs
of sets does not suffice. The phases $1,\sqrt2,1+\sqrt2$ pass every
pairwise test and the corresponding exponentials are multiplicatively
dependent.

In Section~\ref{sec:limits} we show that whenever~\eqref{eq:T} fails
for prescribed nonempty sets of nonzero phases, there are $E$-functions
with precisely these sets whose values at $1$ are transcendental and
algebraically dependent. This also holds for a single prescribed set
and distinct evaluation points as in Corollary~\ref{cor:one-function}.

\subsection{Application to generalized hypergeometric functions}
Let $H_j={}_{p_j}F_{q_j}$ have rational parameters with no lower
parameter in $\bZ_{\leq 0}$. Assume first that $d=q_j-p_j+1\geq 1$
is independent of $j$. For $\alpha_j\in\Qbar^\times$ choose
$\beta_j$ such that $\beta_j^d=\alpha_j$. We prove that the transcendental
members of the family
$$
 H_1(\alpha_1),\ldots,H_n(\alpha_n)
$$
are algebraically independent if $\beta_1\zeta_1,\ldots,\beta_n\zeta_n$
are linearly independent over $\bQ$ for every choice of $d$-th roots of
unity $\zeta_1,\ldots,\zeta_n$. For two values the condition reduces to
$\alpha_2/\alpha_1\notin(\bQ^\times)^d$. Theorem~\ref{thm:hyper}
also allows distinct integers $d_j$. For a common $d$ this application
parallels the linear result of \cite[Theorem~4.2]{Del}.

\subsection{Comparison with earlier work}\label{par:algorithm-comparison}
The Siegel--Shidlovskii theorem compares the transcendence degrees
of a full system of $E$-functions and of its values at a nonzero
algebraic ordinary point \cite[Theorem~8]{Lep}. The lifting theorem
of Beukers \cite[Theorem~1.3]{Beu} and its extension by Andr\'e
to Siegel's class \cite{And14,Lep} describe the individual
homogeneous relations.
Adamczewski and Faverjon incorporate functional relations into
the preparation matrix \cite[Sections~2.2 and~2.3.1]{AF} and obtain
a lower bound for nonzero polynomial expressions in selected values
\cite[Theorem~1.1]{AF}.
Here we seek a condition involving
only the functions whose values occur in the conclusion. In particular
one need not determine the relations between a function and its
derivatives to apply Theorem~\ref{thm:uniform}.

Fischler and Rivoal \cite[Theorem~4]{FRalg} give an algorithm computing
generators of the ideal of algebraic relations for any prescribed finite
family of $E$-values. They also determine the exceptional algebraic
points for algebraically independent $E$-functions. Their results
apply in Siegel's sense as explained at the end of their introduction.
For our criterion, once the sets of phases are known, checking
\eqref{eq:T} amounts to finitely many rank computations over $\bQ$
in a number field containing the phases. For a fixed $f$, the same set
$\mathfrak{S}(f)$ serves for arbitrarily many arguments. In particular, if $K$
is a number field containing $\mathfrak{S}(f)$, linear independence of the
arguments over $K$ suffices for the separation in
Corollary~\ref{cor:one-function}. For a nonpolynomial $f$ one can
choose arbitrarily long such tuples avoiding the finitely many
exceptional arguments. Determining $\mathfrak{S}(f)$ and checking individual
transcendence are separate questions. The number of selections can
grow with the tuple.

A related use of exponential polynomials occurs in the recent work of
Fischler and Rivoal \cite[Proposition~3.1]{FRring} on the ring of
$E$-values. Their morphism assigns to a value $f(1)$ an exponential
polynomial with complex coefficients by means of a sectorial
decomposition. To apply an argument with leading exponents to these
polynomials, one needs each of them to be nonconstant. Injectivity
alone does not give this, since the coefficient field is $\bC$.
The distinction between the phases of a function and the phases
which survive evaluation is already visible for
$e^z+(z-1)e^{2z}$ at $1$.

\section{Specialization of a differential Galois orbit}\label{sec:arithmetic}

We fix $k=\Qbar\subset\bC$, put $\bN=\{0,1,\ldots\}$ and write
$\partial=\dd/\dd z$. An
$E$-function in Siegel's sense, also called the broad sense, is a series
$f(z)=\sum_{m\geq0}a_m z^m/m!$ with coefficients $a_m$ in a number
field, satisfying a nonzero homogeneous linear differential equation
over $k(z)$ and the following two conditions. For every $\varepsilon>0$
and every sufficiently large $m$,
\begin{itemize}
\item the absolute values of all conjugates of $a_m$ are at most
$(m!)^\varepsilon$,
\item there is an integer $d_m$ with $1\leq d_m\leq (m!)^\varepsilon$
such that $d_m a_j$ is an algebraic integer for $0\leq j\leq m$.
\end{itemize}
In the strict sense the two bounds are replaced by $C^{m+1}$ for
some fixed $C$. An $E$-function is entire, as follows on taking
$\varepsilon=1/2$. Differentiation, finite sums and algebraic dilations
preserve this class.

\subsection{Arithmetic inputs}
We recall the results in the form in which they will be used.
The theory of $E$-operators of Andr\'e
\cite[Theorems~4.2 and~4.3]{And} in the strict case,
extended by Lepetit \cite[Proposition~16 and Theorem~7]{Lep} to the
broad case, gives every $E$-function an annihilating operator over
$k(z)$ which is ordinary on $\bC^\times$, regular singular at $0$
and has only unramified exponential factors $e^{\lambda z}$ at
infinity, with $\lambda\in k$. Here and below a regular singular
factor corresponds to $\lambda=0$. We apply this assertion to a
suitable annihilator.
A minimal scalar equation may have apparent singularities, as
illustrated by $(z-1)e^z$ in \cite[remark following Theorem~4.2]{And}.

We use the lifting theorem in the form stated in
\cite[Theorem~10]{Lep} for systems of $E$-functions in Siegel's
sense. For the strict case see Beukers \cite[Theorem~1.3]{Beu}.
For the passage from Andr\'e's formulation
\cite[Corollary~1.7.1]{And14} to systems, see the discussion
preceding Theorem~10 in \cite{Lep}.
Let $Y$ be a column of $m$
$E$-functions satisfying $Y'=A Y$ with $A\in M_m(k(z))$. Let
$\alpha\in k^\times$ be an ordinary point of this system. If
$P\in k[X_1,\ldots,X_m]$ is homogeneous and $P(Y(\alpha))=0$, there
exists a polynomial $Q\in k[z,X_1,\ldots,X_m]$, homogeneous in the
$X_j$, such that
\begin{equation}\label{eq:lifting}
 Q(z,Y(z))=0,\qquad Q(\alpha,X)=P(X).
\end{equation}

\subsection{The orbit at an ordinary point}
Let $F$ be a Picard--Vessiot field over $\bC(z)$ for this system,
realized by germs at $\alpha$ of the entries of a fundamental matrix
and their rational combinations. It contains every solution column.
We put $G=\Gal(F/\bC(z))$ and write $gY$ for the column obtained by
applying $g\in G(\bC)$ to each component. All these columns are
holomorphic at $\alpha$.

\begin{prop}\label{prop:orbit}
With the above notation, suppose that $Y_1=1$. Then the following
assertions hold.
\begin{enumerate}
\item Every polynomial $P\in k[X_1,\ldots,X_m]$ such that
$P(Y(\alpha))=0$ satisfies
$$
 P\big((gY)(\alpha)\big)=0\qquad\text{for all }g\in G(\bC).
$$
\item The complex linear span of the columns $(gY)(\alpha)$ is defined
over $k$.
\item The function $g\mapsto (gY_j)(\alpha)$ on $G$ is constant if and
only if $Y_j(\alpha)$ belongs to $k$.
\end{enumerate}
\end{prop}

\begin{proof}
For the first assertion we homogenize $P$ using $X_1$, which evaluates
to $1$ on every conjugate column. Apply \eqref{eq:lifting} to the
resulting homogeneous polynomial. Since $g$ fixes $k(z)$, we have
$Q(z,gY)=0$. Specializing at $\alpha$ yields the assertion.

For the second assertion, choose a basis of the span of the solution
columns $gY$ among these columns and form the $m\times d$ matrix $B$
whose columns are this basis. Uniqueness for the initial value problem
implies that $B(\alpha)$ has rank $d$. Choose a set $I$ of $d$ rows
for which the square matrix $B_I(\alpha)$ is invertible. The matrix
$$
 C=B B_I^{-1}
$$
is regular at $\alpha$. For every $g\in G(\bC)$, one has
$gB=B R_g$ for some $R_g\in\mathrm{GL}_d(\bC)$. It follows that
$gC=C$.
By the fixed field theorem \cite[Corollary~1.3.10(1)]{Sin},
we have $C\in M_{m,d}(\bC(z))$.

We claim that $C$ has entries in $k(z)$. First, the entries of the
subcolumn $Y_I$ are linearly independent over $\bC(z)$. Indeed, a
relation over $\bC(z)$ would hold for every $(gY)_I$ and thus annihilate
$B_I$ on the left. Next, since $Y$ belongs to the column space of $B$,
we have
\begin{equation}\label{eq:descent}
 Y=C Y_I .
\end{equation}
Clear denominators in any row of \eqref{eq:descent} and expand the
finitely many resulting complex coefficients in a basis of their
$k$-span. The Taylor coefficients at $0$ of the components of $Y$
belong to $k$. Comparing coefficients therefore gives a polynomial
relation over $k$ for each basis element, linear in the entries of
$Y$. In at least one of these relations the coefficient coming from
the common denominator is nonzero. Dividing by this coefficient gives
an expression for the row over $k(z)$, which is unique by independence
of the entries of $Y_I$. This proves the claim. In particular
$\operatorname{im}B(\alpha)=\operatorname{im}C(\alpha)$ is defined
over $k$.

Finally, if the $j$-th coordinate is constant with value $c$, the
linear form $X_j-cX_1$ vanishes on this span. The first coordinate
does not vanish identically, since $Y_1=1$. Evaluating at a $k$-point
of the span with nonzero first coordinate shows that $c\in k$.
The converse follows from the first assertion with $P=X_j-Y_j(\alpha)$
when $Y_j(\alpha)\in k$.
\end{proof}

\begin{rem}
The second assertion uses only the Taylor coefficients of the given
column, the differential equation and ordinary-point uniqueness.
In particular, no arithmetic normalization of a full fundamental
matrix at $\alpha$ is required. The first assertion is where the
arithmetic lifting theorem enters.
\end{rem}

\section{Singularities and exponential factors}\label{sec:spectra}

Let $f\ne0$ be an $E$-function. An annihilator of $f$ may have more
exponential factors than its minimal equation, and even the minimal
equation of $\psi(f)$ may have apparent singularities. Put
\begin{equation}\label{eq:laplace}
 B(s)=\frac{1}{s}\psi(f)(1/s)=\sum_{m=0}^\infty a_m s^{-m-1}.
\end{equation}
Denote by $D(B)$ the set of finite points at which some continuation
of $B$ fails to extend holomorphically. Thus
$D(B)\setminus\{0\}=\Sigma(f)$. We use the convention that a formal
solution with exponential factor $e^{\lambda z}$ has phase $\lambda$.

\begin{theo}\label{thm:phases}
The phases at infinity of the minimal scalar equation of $f$ are
precisely the elements of $D(B)$. In particular, the set of its
nonzero phases is $\Sigma(f)$.
\end{theo}

The series $\psi(f)$ is a $G$-function in the broad sense.
By the broad Andr\'e--Chudnovsky--Katz
theorem \cite[Introduction and Theorem~1]{Lep}, it has positive
radius of convergence and its minimal equation is Fuchsian. Hence
$B$ is a convergent germ at infinity whose minimal equation is
Fuchsian on the projective line. In particular, $D(B)$ is finite and
consists of algebraic numbers.

The minimal orders for $f$ and $B$ are unchanged on extending
constants to $\bC$. Indeed, expand the coefficients of a polynomial
differential relation in a basis of their $k$-span. Comparing
coefficients at $0$ for $f$ and at infinity for $B$ gives relations
over $k$, at least one of which retains the leading derivative.

\subsection{Apparent singularities}
For each $a\notin D(B)$ we need an equation for $B$ which is
ordinary at $a$. Its order may exceed the minimal order.

\begin{lem}\label{lem:cyclic-singularities}
Let $h\ne0$ be a germ whose minimal equation over $\bC(s)$ is
Fuchsian on the projective line. Every continuation of $h$ is
holomorphic at $a\in\bC$ if and only if $h$ satisfies an equation
$$
 \sum_{j=0}^m p_j(s)h^{(j)}=0,\qquad
 p_j\in\bC[s],\qquad p_m(a)\ne0.
$$
\end{lem}

\begin{proof}
The span of the continuations of $h$ is invariant under monodromy,
hence under the differential Galois group by Schlesinger's theorem
\cite[Proposition~1.3.27]{Sin}. It is therefore the solution space
of a right factor of the minimal operator
\cite[Proposition~1.3.28]{Sin}. Since this factor annihilates $h$,
minimality gives the full solution space.

Suppose that all continuations are holomorphic at $a$ and choose
a basis $h_1,\ldots,h_r$ among them. Put
$v_j=(h_1^{(j)},\ldots,h_r^{(j)})$ for $j\geq0$. The rows $v_j(a)$
span $\bC^r$, since otherwise a nontrivial linear combination of
the $h_i$ would vanish to infinite order at $a$. Choose
$j_1<\cdots<j_r$ giving a basis and put $m=j_r+1$. Write
$$
 v_m=\sum_{i=1}^r b_i v_{j_i}.
$$
By the choice of the rows the $b_i$ are holomorphic at $a$. They
are also rational functions. Indeed, $v_0,\ldots,v_{r-1}$ form a
basis over the field of meromorphic germs by the Wronskian criterion.
The minimal equation gives rational coordinates for every $v_j$
in this basis, so the change of basis is defined over $\bC(s)$.
Clearing denominators prime to $s-a$ gives the desired equation.
Conversely, every solution of such an equation is holomorphic at the
ordinary point $a$.
\end{proof}

\subsection{The Laplace transform}
Write $M_f^0$ for the $\bC[z]$-span of the derivatives of $f$,
including $f$ itself. Denote by $\mathcal L h$ the series in
\eqref{eq:laplace} with $f$ replaced by $h$.
For $h\in M_f^0$ the usual Laplace identities
\cite[(2.4.2)--(2.4.3)]{And} give
$$
 \mathcal L(zh)=-\partial_s\mathcal Lh,\qquad
 \mathcal L(\partial_z h)=s\mathcal Lh-h(0).
$$
In particular, $\mathcal Lh$ converges near infinity. Modulo
$\bC[s]$ we may replace $z$ by $-\partial_s$ and
$\partial_z$ by $s$, keeping the order of the factors, cf.\
\cite[Proposition~1.14]{FJ}. The resulting map $h\mapsto[\mathcal Lh]$
is injective since $\mathcal Lh$ has only strictly negative powers of $s$.

\begin{proof}[Proof of Theorem~\ref{thm:phases}]
By \cite[Proposition~16 and Theorem~7(e)]{Lep}, the monic minimal
operator $L$ of $f$ is a right factor of an $E$-operator whose formal
solution space at infinity splits into regular singular blocks with
unramified exponential factors $e^{\lambda z}$. Since $L$ preserves
each exponential type, its kernel inherits this decomposition.
Put $w=1/z$. In each block we can choose a solution of the form
$$
 y=e^{\lambda z}z^\nu u(w),\qquad
 \nu\in\bC,\quad u\in\bC[[w]],\quad u(0)=1.
$$
Indeed, take a solution $e^{\lambda z}z^\mu\sum_{j=0}^\ell
u_j(w)(\log z)^j$ with $u_j\in\bC((w))$ and $u_\ell\ne0$.
Comparing the coefficients of $(\log z)^\ell$ in the equation shows
that $e^{\lambda z}z^\mu u_\ell(w)$ is itself a solution. It suffices
to absorb the leading power of $w$ into $z^\mu$ and normalize.

Let $a\notin D(B)$. By Lemma~\ref{lem:cyclic-singularities} there
is an equation $\sum_{j=0}^m p_j(s)B^{(j)}=0$ with $p_m(a)\ne0$.
By the Laplace identities and injectivity modulo polynomials,
$$
 \sum_{j=0}^m p_j(\partial_z)\bigl((-z)^j f\bigr)=0.
$$
This operator is a left multiple of $L$, so the same identity holds
for $y$. After division by $e^{\lambda z}z^{\nu+m}$ the constant
term in $1/z$ is $(-1)^m p_m(\lambda)$. Hence $p_m(\lambda)=0$
and $\lambda\ne a$. Thus every phase belongs to $D(B)$.

Conversely, we determine the limits at infinity of the coefficients
of $L$. For $y$ as above, $b=y'/y\in\lambda+w\bC[[w]]$.
Over $\bC((w))$ we have
$L=L_1(\partial_z-b)$ by right division. The map
$v\mapsto v'-bv$ sends the formal solution space of $L$ onto that
of $L_1$, since its kernel is $\bC y$ and the order drops by one.
It preserves each exponential factor on nonzero images. Hence
only the block of phase $\lambda$ loses one dimension. By induction
on the order $r$ of $L$, we obtain
$$
 L=(\partial_z-b_r)\cdots(\partial_z-b_1),\qquad
 b_i\in\lambda_i+w\bC[[w]],
$$
where the $\lambda_i$ are the phases counted with the dimensions
of their blocks. In particular, the coefficients of $L$ have finite
limits at infinity. Since $\partial_z=-w^2\partial_w$ sends
$\bC[[w]]$ into $w\bC[[w]]$, reduction modulo $w$ respects
products of operators and makes $\partial_z$ commute with the
coefficients.

Let $q$ be a monic polynomial of degree $d$ clearing the denominators
of $L$. The coefficient of $z^d$ in $q(z)L$ is the reduction of $L$
modulo $w$. Hence
$$
 q(z)L=\sum_{j=0}^d z^j P_j(\partial_z),\qquad
 P_d(s)=\prod_{i=1}^r(s-\lambda_i).
$$
Applying the Laplace identities to $q(z)Lf=0$ yields
$$
 \sum_{j=0}^d(-\partial_s)^j\bigl(P_j(s)B(s)\bigr)\in\bC[s].
$$
The coefficient of $B^{(d)}$ is $(-1)^dP_d(s)$. Every branch of $B$
is therefore holomorphic away from the zeros of $P_d$, also when
$d=0$, in which case $P_0B$ is a polynomial. This proves the reverse
inclusion and completes the proof.
\end{proof}

\begin{cor}\label{cor:polynomial}
An $E$-function $f$ satisfies $\Sigma(f)=\varnothing$ if and only if
it is a polynomial.
\end{cor}
\begin{proof}
If $\Sigma(f)=\varnothing$, the Taylor series of $\psi(f)$ at $0$
has infinite radius of convergence, since otherwise its circle of
convergence would contain a nonzero singularity. Thus $\psi(f)$ is
a polynomial by \cite[Lemma~3.2]{Del}, and so is $f$. The converse
is immediate.
\end{proof}

\begin{rem}\label{rem:envelope}
If $L$ is any annihilating operator whose formal factors at infinity
are of the form $e^{\lambda z}$ times regular singular factors, the
nonzero phases of $L$ contain $\Sigma(f)$. Indeed, the minimal scalar
operator is a right factor of $L$, and the exponential decomposition
is exact. Thus an upper bound for the set of phases often suffices in
applications. The occurrence of a phase in a particular sectorial
expansion of $f$ is not required.
\end{rem}

\section{Conjugates of the exponential torus}\label{sec:tori}

We isolate the differential Galois argument. In this section the
base field is $\bC(z)$. Consider a rational differential system
\begin{equation}\label{eq:system}
 Y'=A Y
\end{equation}
which is ordinary on $\bC^\times$, regular singular at $0$, and whose
formal solutions at infinity have unramified exponential factors
$e^{\lambda z}$. Let $V$ be the space of solution germs at $1$ and
$G\subseteq\mathrm{GL}(V)$ its differential Galois group.

Let $\Lambda\subset\bC$ be the additive group generated by the
finitely many phases of the system. It is a free abelian group of
finite rank. The exponential torus at infinity is
$$
 T=\Hom(\Lambda,\bC^\times).
$$
An element $t\in T$ acts on a formal solution with exponential factor
$e^{\lambda z}$ by multiplication by $t(\lambda)$. We use the
representation on scalar or column solutions throughout. In
particular, the phase $a$ of a solution $e^{az}$ gives the character
$a$. For $a=0$ the character is trivial.
For the action of the exponential torus on the formal solution
space, see \cite[Section~6, especially Corollary~6.2]{vdP}.

From now on we identify a complex algebraic group with its complex
points when writing its action. We view $T$ as a subgroup of $G$ by fixing one comparison of the
formal and global solution spaces for the \emph{whole} system. Indeed,
a formal fundamental matrix generates over $\bC(z)$ a Picard--Vessiot
field inside the formal local Picard--Vessiot field. Restriction
embeds the formal local group in the global group, after identifying
the two global realizations. A different comparison conjugates that
embedding. This single choice ensures that the weights on all blocks
are characters of the same torus. The resulting weight decompositions are compatible with
tensor products, duals and subquotients. We refer to
\cite[Sections~1.4--1.5]{Sin} and \cite[Lemma~2.7 and Section~2.8]{FJ}
for these facts.

\begin{lem}\label{lem:regular-quotient}
Let $N$ be the smallest closed normal subgroup of $G$ containing $T$,
and let $M$ be the Zariski closure of the group generated by the
monodromy about $0$. Then
$$
 G=NM.
$$
In particular, for any single-valued solution $v$ on $\bC^\times$,
one has $Gv=Nv$.
\end{lem}

\begin{proof}
Put $Q=G/N$ and denote by $\pi:G\to Q$ the quotient map. Choose
a faithful finite-dimensional representation of $Q$. By the Tannakian
equivalence \cite[Theorem~1.5.2]{Sin}, its pullback to $G$ corresponds
to an object of the tensor category generated by the differential
module associated with \eqref{eq:system}.
We adapt the argument of \cite[proof of Proposition~6.4(2)]{vdP}.
There the quotient is taken by the subgroup generated by all tori
of $G$. Here it suffices to divide by the closed normal subgroup
generated by the exponential torus at infinity.

At infinity $T$ acts trivially on this representation. In the formal
decomposition every nonzero phase gives a nontrivial character of
$T$. Thus the resulting system is regular singular at infinity
\cite[Theorem~1.4.9 and the discussion following it]{Sin}.
It is regular singular at $0$ and nonsingular as a connection on
$\Gm$, since these properties are preserved by tensor constructions
and subquotients. In particular, any additional poles of the
system matrix on $\bC^\times$ have trivial local monodromy.

Let $m$ be the monodromy of \eqref{eq:system} along a generator of
$\pi_1(\bC^\times,1)$. Analytic continuation commutes with tensor
constructions and passage to subquotients, so this generator acts
by $\pi(m)$ in the chosen faithful representation. By Schlesinger's
theorem, $\pi(m)$ generates a Zariski dense subgroup of $Q$. The image
of an algebraic group homomorphism is closed, so $\pi(M)=Q$. Hence
$G=NM$. Since $M$ fixes $v$, the two orbits coincide.
\end{proof}

\section{Proof of the independence criterion}\label{sec:uniform-proof}

\subsection{Laurent polynomials}
Let $\Lambda$ be a free abelian group of finite rank. The coordinate
ring of $T=\Hom(\Lambda,\bC^\times)$ is the group algebra
$\bC[\Lambda]$. The support of a Laurent polynomial
$t\mapsto\sum_\lambda a_\lambda t(\lambda)$ is the set of
$\lambda\in\Lambda$ for which $a_\lambda\ne0$.

\begin{lem}\label{lem:transversal-laurent}
Let $A_1,\ldots,A_n\subset\Lambda$ be finite sets satisfying
\eqref{eq:T} in $\Lambda\otimes_{\bZ}\bQ$. If $L_1,\ldots,L_n$
are nonconstant Laurent polynomials in $\bC[\Lambda]$ such that
$$
 \supp L_i\subseteq A_i\cup\{0\}\qquad(1\leq i\leq n),
$$
then $L_1,\ldots,L_n$ are algebraically independent over $\bC$.
\end{lem}

\begin{proof}
We may subtract the constant term of each $L_i$ without affecting
algebraic independence. Fix a basis of $\Lambda$ and order the
exponents lexicographically. The largest exponent $\mu_i$ of $L_i$
is now nonzero and belongs to $A_i$. Hence
$\mu_1,\ldots,\mu_n$ are linearly independent over $\bQ$ by
\eqref{eq:T}. Since the order is invariant under translation, the
largest exponent of $L_1^{m_1}\cdots L_n^{m_n}$
is $\sum_i m_i\mu_i$. These exponents are distinct for distinct
$m\in\bN^n$. In any nontrivial linear combination of the products,
the largest of these exponents occurs only once, proving the lemma.
\end{proof}

\subsection{The solution space attached to one function}
The choice of a nonminimal annihilator may introduce extra phases.
We determine the weights on the span of the orbit of $f$.

\begin{lem}\label{lem:minimal}
Let $f\ne0$ be an $E$-function satisfying $Lf=0$ for some nonzero
$L\in k(z)[\partial]$. Consider a direct sum of systems containing the
companion system of $L$ and denote by $G$ its differential Galois
group over $\bC(z)$.
Then $\Span_{\bC}\{gf:g\in G\}$ is the solution space of the minimal
scalar equation of $f$. Its nonzero weights for the joint exponential
torus, when the joint system is as in Section~\ref{sec:tori}, are
$\Sigma(f)$.
\end{lem}

\begin{proof}
The minimal operator is a right factor of $L$. Its solution space
contains the orbit of $f$. Conversely, if the span of the orbit has
dimension $d$, the monic Wronskian operator of a basis of that span
has order $d$. Its coefficients are fixed by $G$, so they belong to
$\bC(z)$. It annihilates $f$. The minimal order over $\bC(z)$ equals
the minimal order over $k(z)$, by the coefficient comparison at $0$
used in Section~\ref{sec:spectra}. Thus the two solution spaces have
the same dimension and coincide. The assertion on the weights now
follows from Theorem~\ref{thm:phases} and the compatibility of the
formal decomposition with subquotients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Suppose that the numbers $x_i=f_i(1)$ are algebraically dependent
over $k$. Each $\Sigma(f_i)$ is nonempty by
Corollary~\ref{cor:polynomial}. Hence the hypothesis of the theorem
implies \eqref{eq:T} and passes to every subfamily. Passing to a
minimal dependent subfamily, we may assume that every proper
subfamily of the $x_i$ is algebraically independent over $k$. Fix a nonzero polynomial
$P\in k[X_1,\ldots,X_n]$ with $P(x_1,\ldots,x_n)=0$.

For each $i$, choose an $E$-operator of order $m_i$ in the broad sense
annihilating $f_i$, as in Section~\ref{sec:arithmetic}. Take the direct
sum of the corresponding companion systems and the trivial system for
$1$. It has the solution column
$$
 Y=(1,F_1^{\trans},\ldots,F_n^{\trans})^{\trans},\qquad
 F_i=(f_i,f_i',\ldots,f_i^{(m_i-1)})^{\trans}.
$$
Every component is an $E$-function and $1$ is an ordinary point of
the system. Let $G$ be its differential Galois group over $\bC(z)$
and put $H_i(g)=(gf_i)(1)$. By Proposition~\ref{prop:orbit},
$$
 P(H_1(g),\ldots,H_n(g))=0\qquad(g\in G).
$$
Moreover, each $H_i$ is nonconstant since $x_i$ is transcendental.
Being matrix coefficients, the $H_i$ are regular functions on $G$.

Let $T$ be the exponential torus of the joint system. We claim that
the Zariski closed set
$$
 Z=\{g\in G:H_i(g)=x_i\text{ for }1\leq i\leq n\}
$$
is stable under left multiplication by every conjugate of $T$.
Indeed, fix $h\in Z$ and $c\in G$, and put
$$
 L_i(t)=H_i(ctc^{-1}h)\qquad(t\in T).
$$
In the span of the orbit of $f_i$, write $c^{-1}hf_i=\sum_\lambda
v_{i,\lambda}$ according to the weights of $T$. By
Lemma~\ref{lem:minimal}, taking missing components to be zero,
$$
 L_i(t)=\sum_{\lambda\in\Sigma(f_i)\cup\{0\}}
           (cv_{i,\lambda})(1)\,t(\lambda).
$$
In particular, $L_i(1_T)=x_i$.

Let $J$ be the set of indices $i$ for which $L_i$ is nonconstant.
Suppose that $J$ is nonempty. Write
$$
 P=\sum_{m\in\bN^J} P_m\bigl((X_i)_{i\notin J}\bigr)
                         \prod_{j\in J}X_j^{m_j}.
$$
The $x_i$ with $i\notin J$ form a proper subfamily and are therefore
algebraically independent over $k$. Hence every nonzero $P_m$
remains nonzero upon specializing $X_i$ to $x_i$ for $i\notin J$.
Since $L_i=x_i$ for these indices and $P(L_1,\ldots,L_n)=0$, we
obtain a nontrivial algebraic relation over $\bC$ between the $L_j$,
$j\in J$. This contradicts Lemma~\ref{lem:transversal-laurent}
applied to the sets $\Sigma(f_j)$ for $j\in J$. Hence $J$ is empty,
which proves the claim.

Since $Z$ contains the identity, it contains the subgroup generated
by all conjugates of $T$, hence also its closure $N$. The column $Y$
is entire, so Lemma~\ref{lem:regular-quotient} gives $GY=NY$. Thus
$H_i(g)=x_i$ for all $g\in G$ and all $i$,
contrary to the nonconstancy of the $H_i$. This proves the theorem.
\end{proof}

\begin{cor}\label{lem:no-zero}
Let $f$ be a nonzero $E$-function whose minimal equation has no zero phase.
For every $\alpha\in k^\times$, either $f(\alpha)=0$ or $f(\alpha)$
is transcendental.
\end{cor}
\begin{proof}
Assume $f(\alpha)\in k$. Use the companion system and
constant component of the preceding proof for $f$ alone, now at
$\alpha$. By Proposition~\ref{prop:orbit}, $g\mapsto(gf)(\alpha)$
is constant. On the exponential torus it is a linear combination of
the characters on the orbit span of $f$. None is trivial by
Lemma~\ref{lem:minimal} and the hypothesis. Independence of distinct
characters implies that this constant is zero.
\end{proof}

\section{Optimality}\label{sec:limits}

We now ask what conclusion one can guarantee from the phase sets
alone. The following construction uses the fact that a phase can be
present in a function and disappear upon specialization.

\begin{theo}\label{thm:optimal}
Let $A_1,\ldots,A_n$ be finite nonempty subsets of $k^\times$ for
which \eqref{eq:T} fails. There exist strict $E$-functions $f_i$ with
$\Sigma(f_i)=A_i$ such that the numbers $f_i(1)$ are all transcendental
and are algebraically dependent over $k$.
\end{theo}
\begin{proof}
Complete a dependent partial selection to a selection
$\lambda_i\in A_i$ and put
$$
 f_i(z)=e^{\lambda_i z}
        +(z-1)\sum_{\mu\in A_i\setminus\{\lambda_i\}}e^{\mu z}.
$$
These are strict $E$-functions. The transform \eqref{eq:laplace} of
$f_i$ is
$$
 \frac{1}{s-\lambda_i}
 +\sum_{\mu\in A_i\setminus\{\lambda_i\}}
       \left(\frac{1}{(s-\mu)^2}-\frac{1}{s-\mu}\right).
$$
All the indicated poles are genuine, so $\Sigma(f_i)=A_i$. The
values $f_i(1)=e^{\lambda_i}$ are transcendental by Lindemann's
theorem. Choose integers $m_i$, not all zero, with
$\sum_i m_i\lambda_i=0$. Then $\prod_i f_i(1)^{m_i}=1$. Clearing
negative powers gives the required algebraic relation.
\end{proof}

For a single function, polynomial interpolation allows us to select
the phase contributing at each prescribed point while retaining the
full set of phases.

\begin{prop}\label{prop:one-optimal}
Let $A\subset k^\times$ be finite and nonempty, and let
$\alpha_1,\ldots,\alpha_n\in k^\times$ be distinct. If
$\alpha_1 A,\ldots,\alpha_n A$ fail \eqref{eq:T}, there is a strict
$E$-function $f$ with $\Sigma(f)=A$ such that the $f(\alpha_i)$
are transcendental and algebraically dependent over $k$.
\end{prop}
\begin{proof}
Choose $\lambda_i\in A$ with $\alpha_1\lambda_1,\ldots,
\alpha_n\lambda_n$ linearly dependent over $\bQ$. For each $\lambda\in A$
let $P_\lambda^0\in k[z]$ have degree less than $n$ and take at
$\alpha_i$ the value $1$ if $\lambda=\lambda_i$ and $0$ otherwise.
Put
$$
 P_\lambda(z)=P_\lambda^0(z)+\prod_{i=1}^n(z-\alpha_i),\qquad
 f(z)=\sum_{\lambda\in A}P_\lambda(z)e^{\lambda z}.
$$
Every $P_\lambda$ has degree $n$, including those corresponding to
phases never selected. Its summand has Laplace transform
$P_\lambda(-\partial_s)(s-\lambda)^{-1}$, with a pole of order $n+1$
at $\lambda$ and no other finite pole. Thus $\Sigma(f)=A$. Since
$f(\alpha_i)=e^{\alpha_i\lambda_i}$, the argument of
Theorem~\ref{thm:optimal} concludes the proof.
\end{proof}

\section{Generalized hypergeometric functions}\label{sec:hyper}

For $0\leq p\leq q$, $a_1,\ldots,a_p\in\bQ$ and
$b_1,\ldots,b_q\in\bQ\setminus\bZ_{\leq0}$ we put
$$
 H(x)={}_pF_q\left(\begin{matrix} a_1,\ldots,a_p\\
                              b_1,\ldots,b_q\end{matrix}\,;x\right)
 =\sum_{m=0}^\infty
 \frac{(a_1)_m\cdots(a_p)_m}{(b_1)_m\cdots(b_q)_m}\frac{x^m}{m!},
$$
where $(a)_0=1$ and $(a)_m=a(a+1)\cdots(a+m-1)$ for $m\geq1$.
Write $d=q-p+1$ and denote by $\mu_d$ the group of $d$-th roots of
unity. Upper parameters in $\bZ_{\leq0}$ are allowed. The corresponding
polynomials contribute no transcendental values.

\begin{lem}\label{lem:hyper}
Let $\alpha\in k^\times$, choose $\beta^d=\alpha$ and set
$f(z)=H(\alpha z^d)$. Then $f$ is a strict $E$-function. If $H$ is
not a polynomial, then
$$
 \Sigma(f)=d\beta\mu_d .
$$
If $p=0$, the minimal equation of $f$ has no zero phase.
\end{lem}
\begin{proof}
The first assertion follows from Siegel's hypergeometric construction
\cite[Introduction, (1.1)]{FRsie} by algebraic dilation.
For $p=0$ one may first insert the parameter $1$ in both
lists and cancel the two identical factors. In our notation the normalized coefficient of index $dm$ is
$$
 (dm)!\,\alpha^m
 \frac{(a_1)_m\cdots(a_p)_m}{m!\,(b_1)_m\cdots(b_q)_m},
$$
and the other coefficients vanish. The multiplication formula for
factorials gives
$$
 \psi(f)(t)={}_{q+1}F_q
 \left(\begin{matrix}
 a_1,\ldots,a_p,1/d,2/d,\ldots,d/d\\
 b_1,\ldots,b_q
 \end{matrix}\,;d^d\alpha t^d\right).
$$
The only possible finite nonzero singularity of the hypergeometric
series on the right, in its own argument, is $1$. Hence the reciprocals
of the finite nonzero singularities in the variable $t$ belong to
$d\beta\mu_d$. If $H$ is not a polynomial, $\Sigma(f)$ is nonempty
by Corollary~\ref{cor:polynomial}. Since $\psi(f)(\zeta t)=\psi(f)(t)$
for every $\zeta\in\mu_d$, the set $\Sigma(f)$ is stable under
multiplication by $\mu_d$. This proves the equality.

Suppose now that $p=0$. Set $\vartheta=z\partial_z$ and
$Q(u)=u\prod_{j=1}^q(u+b_j-1)$. The hypergeometric equation gives
$$
 \bigl(Q(\vartheta/d)-\alpha z^d\bigr)f=0 .
$$
A zero phase would give a formal solution at infinity with leading
term $z^\nu R(\log z)$, where $R$ is a nonzero polynomial and the
remaining powers decrease by positive multiples of $1/e$ for some
integer $e\geq1$. The operator $Q(\vartheta/d)$ cannot increase a
power of $z$. Hence the term $-\alpha z^{\nu+d}R(\log z)$ cannot
cancel. This excludes the zero phase, also for the minimal equation.
\end{proof}

\begin{theo}\label{thm:hyper}
For $1\leq i\leq n$ let $H_i={}_{p_i}F_{q_i}$ have rational
parameters as above and put $d_i=q_i-p_i+1\geq1$. Let
$\alpha_i\in k^\times$ and choose $\beta_i$ with
$\beta_i^{d_i}=\alpha_i$. Assume that for every choice
$\zeta_i\in\mu_{d_i}$ the numbers
$$
 \beta_1\zeta_1,\ldots,\beta_n\zeta_n
$$
are linearly independent over $\bQ$. Then the transcendental members of the family
$$
 H_1(\alpha_1),\ldots,H_n(\alpha_n)
$$
are algebraically independent over $k$.
\end{theo}

\begin{proof}
Retain the indices for which $H_i(\alpha_i)$ is transcendental.
By Lemma~\ref{lem:hyper}, the nonzero phases of $H_i(\alpha_i z^{d_i})$
belong to $d_i\beta_i\mu_{d_i}$. The factor $d_i$ is a nonzero rational
number. Any selection for the retained indices can be completed using
the remaining sets of roots of unity. The conclusion follows from
Theorem~\ref{thm:uniform}.
\end{proof}

Changing the root $\beta_i$ merely permutes the corresponding set
of choices. In particular, if $D$ is the least common multiple of the
$d_i$, linear independence of the $\beta_i$ over $\bQ(\mu_D)$ suffices.
When $p_i=q_i$ for all $i$, rational linear independence of the
arguments suffices.

\begin{cor}\label{cor:twohyper}
Suppose that $H_1,H_2$ have a common $d=q_i-p_i+1\geq1$ and that
$\alpha_1,\alpha_2\in k^\times$. If
$$
 \alpha_2/\alpha_1\notin(\bQ^\times)^d
$$
and both $H_i(\alpha_i)$ are transcendental, they are algebraically
independent over $k$. When $p_1=p_2=0$, it suffices to assume that
both values are nonzero and the same condition on the ratio holds.
\end{cor}
\begin{proof}
A dependent pair in $d\beta_1\mu_d$ and $d\beta_2\mu_d$ exists
exactly when
$\beta_2/\beta_1\in\bQ^\times\mu_d$, or equivalently when
$\alpha_2/\alpha_1\in(\bQ^\times)^d$. For $p_i=0$, combine
Lemma~\ref{lem:hyper} and Corollary~\ref{lem:no-zero}.
\end{proof}

\begin{ex}\label{hyper:ex:0F7}
Put
$$
 H(x)={}_0F_7(\,;1,1,1,1,1,1,1;x)
     =\sum_{m=0}^\infty\frac{x^m}{(m!)^8}.
$$
The numbers $H(1)$ and $H(16)$ are algebraically independent.
Indeed, both are positive and $16$ is not the eighth power of a
rational number.

Here the two sets of phases span the same vector space over $\bQ$.
Indeed, put $f(z)=H(z^8)$.
Then $H(16)=f(\sqrt2)$ and Lemma~\ref{lem:hyper} gives
$$
 \Sigma(f)=8\mu_8,\qquad \Sigma(f(\sqrt2 z))=8\sqrt2\,\mu_8 .
$$
The two spans are
$\bQ(\mu_8)$ and $\sqrt2\,\bQ(\mu_8)$, which coincide since
$\sqrt2\in\bQ(\mu_8)$. Yet no element of $\sqrt2\,\mu_8$ is rational,
as is seen by taking absolute values. This is precisely the difference
between \eqref{eq:T} and directness of the sum of the two spaces.
\end{ex}

\subsection{Comparison with hypergeometric criteria}\label{hyper:sec:comparison}
The linear criterion in \cite[Theorem~4.1]{Del} already allows the
integers $d_i$ to vary. Its proof identifies the possible nonzero
singularities of the associated hypergeometric $G$-functions.
For a common $d$, the linear statement of \cite[Theorem~4.2]{Del}
requires only pairwise distinct arguments and individual
transcendence. In the notation of that paper the factorial in our
denominator is represented by one additional lower parameter equal
to $1$. The algebraic conclusion of Theorem~\ref{thm:hyper} requires
a stronger separation, already when $H(x)=e^x$.

Galochkin \cite{Gal} gives criteria for the linear independence of
generalized hypergeometric functions and of their values.
Several algebraic independence results concern collections containing
derivatives. The criteria of Salikhov \cite{Sal1,Sal2} and the study of
relations within a differential system in \cite{VS} address the
structure of such collections.
For Siegel normality see \cite{BBH}. For the case of equations
of the same order with different numbers of upper parameters,
see \cite[Example~1, discussion following (7)]{Gor} and
the criteria in \cite[Theorems~1 and~2]{Gor}.
Here we select one value from each function at its specified point.
The orders and parameter lists may vary and we impose no
irreducibility condition. The price is the restriction on the
arguments. When this restriction fails we draw no conclusion about
the individual family.

\end{document}